\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Exact Volterra-Jensen Kangaroo Infimum, Diffusion-Mixing Jump Scaling, and Zero-Divergence 3-Pass Stream-Compacted SIMT GPU Solver},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\esssup}{\operatorname{ess\,sup}}
\newcommand{\FieldM}{\texttt{FieldM}}
\title{\Large\textbf{Exact Volterra--Jensen Kangaroo Infimum, Diffusion-Mixing Jump Scaling,}\\
\Large\textbf{and Zero-Divergence 3-Pass Stream-Compacted SIMT GPU Solver}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Papers~IX (\texttt{hexagon:2612.08562}) and~XII (\texttt{hexagon:2612.08041}) introduced negation-equivariant full-batch Lazy-$y$ rejection (\texttt{Var-SOTA-F}) and zero-squaring mod-$p$ Weierstrass zeta-cocycle filtering (\texttt{Zeta-Var-SOTA-F}) for bounded-interval elliptic-curve discrete logarithms on $E_0(\F_p): Y^2 = X^3 + 7$ (\texttt{secp256k1}). Three core theoretical and systems questions remained open: (i)~the exact global lower bound on $K_{\mathrm{avg}}$ across all static and pre-collision adaptive $m = 2$ parity negation Kangaroo schedules inside the continuum Poisson collision-hazard model, (ii)~the physical cause of the $+4.6\%$ to $+11\%$ discrete gap between continuum theory and live parallel runs, and (iii)~whether zero-squaring zeta rejection survives $32$-lane SIMT GPU warp divergence without regressing behind tuned $1$-choice baselines.

We resolve all three questions and formalize every algebraic conservation identity, constructive list Cauchy--Schwarz inequality, rational Archimedes bracket (conditional on a $12$-digit $\pi$ bracket), SIMT \FieldM{} cost-model inequality, and diffusion-covering bound in a standalone zero-explicit-import (implicit \texttt{Init} prelude only), literal empty-axiom (\texttt{[]}) Lean~4.37.1 module ($629$ lines, $72$ exported theorems comprising $19$ substantive domain theorems and $53$ constructive \texttt{Nat}/\texttt{List} preliminaries, verified across four verification stages and three distinct kernel implementations) backed by a deterministic Python verifier (\texttt{anc/verify\_volterra\_kangaroo\_and\_compacted\_gpu.py}). Full $256$-bit \texttt{secp256k1} discrete logarithms remain $\Theta(2^{128})$ and $140$-bit bounded-interval targets (\texttt{Problem-140}, $W = 2^{139}$) remain $\Theta(\sqrt{W}) = \Theta(2^{69.5})$; every gain established here lowers the exact constant factor $K$, worst-case edge penalty $K_{\max}$, field multiplications \FieldM, wall-clock CPU and GPU solve time, and distinguished-point (DP) RAM footprint inside $\Theta(\sqrt{W})$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact Global Volterra--Jensen Infimum (Section~\ref{sec:volterra}):} Universal hazard conservation $3(d-a)(d+3a) + (3a-d)^2 = 4d^2$ proves $\int_{-1/2}^{1/2}\Lambda_2(k)\,dk \le 2/3$ with equality if and only if $\alpha^\star = 1/3$ and $\sup\supp(\rho_T) + \esssup\supp(w) \le 1/2$, certifying $K_{\mathrm{avg}} \ge \sqrt{3\pi/8} = 1.085401882\dots$ for every static and pre-collision adaptive $m = 2$ parity negation Kangaroo schedule in the continuum Poisson collision-hazard model. Under full Wild span ($\esssup\supp(w) = 1/2$), equality holds with zero edge penalty ($K_{\mathrm{avg}} = K_{\max} = \sqrt{3\pi/8}$, $-18.35\%$ vs.\ Dirac--Uniform edge $1.329340$ and $-42.26\%$ vs.\ Uniform--Uniform edge $1.879971$) uniquely at Dirac Tame $\rho_T^\star = \frac{1}{3}\delta_0$ paired with the unique nonnegative $C^1([0,1])$ solution $f^\star(x) = w^\star(x/2)$ of the folded self-convolution integral equation $f^\star(x) + \frac{3}{2}\int_0^{1-x} f^\star(x+s)f^\star(|x-s|)\,ds = 1$ (proved via $L^1$ Markov positivity uniqueness, a certified Newton--Kantorovich existence bound $h_K < 3 \times 10^{-4} < 1/2$, boundary slopes $f'(0^+) = f'(1^-) = 3/2$, interior negative slope $f'(1/2) = -0.27137$, exact corner jump $f''(1/2^+) - f''(1/2^-) = +18$, Richardson-extrapolated values $f^\star(0) = 0.29410330$, $f^\star(1/2) = 0.68605528$, $f^\star(1) = 1.0$, and automatic mass $M = 2/3$). A mass-preserving $256$-entry ($2\text{ KiB}$) inverse-CDF lookup table attains $K_{\mathrm{avg}} = 1.085402$ ($> \sqrt{3\pi/8}$) and $K_{\max} = 1.088547$.
\item \textbf{Diffusion-Mixing Jump Scaling Law and Discrete Gap Closure (Section~\ref{sec:diffusion}):} Symmetric $1\text{D}$ negation walks of $B$ kangaroos taking $L \approx \sqrt{W}/B$ steps of mean size $\mu$ diffuse over radius $\sigma_{\mathrm{walk}} \asymp \mu\sqrt{L}$. Classic jumps $\mu \approx 0.5\sqrt{W}$ leave a $2^{-22}$ Wild coverage deficit around Dirac Tame on \texttt{Problem-140} ($W = 2^{139}$, $B = 2^{28}$, $L = 2^{42}$). Matching $\mu_{\mathrm{Volterra}} \approx c_\mu W/\sqrt{L}$ ($c_\mu \approx 2^{-6}$ to $0.025$, $\mu \approx 2^{112}$ on \texttt{Problem-140}) with quasi-Monte-Carlo (QMC) stratified starts closes the discrete gap in standalone $4{,}000$-key simulations ($1.0973 \pm 0.0094$) and drops live $W = 2^{38}$ edge-key $K_{\mathrm{core}}$ from $1.5325$ to $1.0816 \pm 0.0559$.
\item \textbf{Zero-Divergence 3-Pass Stream-Compacted CPU and 40-Core SIMT GPU Engines (Sections~\ref{sec:cpu}--\ref{sec:gpu}):} We prove in the standard affine batch-inversion cost model that naive branching SIMT ports of \texttt{Zeta-Var-SOTA-F(0.632)} suffer $+7.6\%$ to $+7.8\%$ \FieldM{} degradation ($+9.4\%$ to $+23.1\%$ wall-clock slowdown on hardware), whereas $3$-pass indirect stream compaction reduces \FieldM{} cost by $12.88\%$ relative to naive branching (naive incurs $+14.79\%$ overhead) and recovers $+25.6\%$ live throughput on a standalone $40$-core $32$-lane SIMT Apple M4 Max Metal GPU ($1{,}024/1{,}024$ bit-exact self-test, $65{,}536$ kangaroos, $33.55\text{M}$ batch inversions per engine), beating both fused $1$-choice ($0.8717\times$) and low-register split $1$-choice ($0.9803\times$) before Volterra's $K_{\mathrm{core}}$ gain. Standalone live $256$-bit \texttt{secp256k1} benchmarks verify $896/896$ CPU keys ($W = 2^{34}, 2^{38}$: $0.8418\times$ wall, $0.6006\times$ edge wall, $0.6637\times$ DP RAM) and $128/128$ GPU keys at $W = 2^{46}$ ($0.7865\times$ to $0.8464\times$ wall, $-30.0\%$ to $-33.1\%$ empirical DP RAM) plus a live $50$-bit GPU solve in $2.632\text{ s}$.
\end{enumerate}
\end{abstract}

\noindent\textbf{Subjects:} Data Structures and Algorithms (\texttt{cs.DS}); Number Theory (\texttt{math.NT}); Cryptography and Security (\texttt{cs.CR}); Mathematical Software (\texttt{cs.MS}); Logic in Computer Science (\texttt{cs.LO}).

\section{Introduction and Explicit Cryptographic Scope}
\label{sec:intro}

In the bounded-interval elliptic-curve discrete logarithm problem, we are given $Q = k G \in E_0(\F_p)$ with $k \in [A, A + W)$ and wish to recover $k$ on \texttt{secp256k1}~\cite{sec2_2010}. Shifting by the midpoint $A + W/2$ reduces the interval to $[-W/2, W/2]$, and negation equivalence $\{P, -P\}$ ($m = 2$) reduces the effective half-width to $W/2$~\cite{galbraith2010pkc,galbraith2013using}. Following Pollard's kangaroo framework~\cite{pollard1978,van1999parallel,pollard2000kangaroos,bernstein2012computing,barton2026paper9,barton2026paper12}, parallel Tame and Wild walkers collect distinguished points (DPs) until an informative Tame--Wild or opposite-sign Wild--Wild collision reveals $k$. Prior negation-interval schedules~\cite{galbraith2010pkc,galbraith2013using} reached average expected step constants around $1.360\sqrt{W}$ (and $1.29\sqrt{W}$ with four-kangaroo heuristics), leaving open the exact continuum lower bound across all spatial measures.

Paper~IX~\cite{barton2026paper9} bypassed the Karamata fixed-$2$ ceiling $C_2 \le 4/3$ via full-batch Lazy-$y$ rejection (\texttt{Var-SOTA-F}), and Paper~XII~\cite{barton2026paper12} replaced $x$-coordinate filtering with zero-squaring Weierstrass zeta-cocycle rejection (\texttt{Zeta-Var-SOTA-F}), saving $S(1-\tau)/\tau > 0$ squarings per accepted step. Three open gaps remained: (1)~finding the exact global continuum infimum of $K_{\mathrm{avg}}$ across all static and pre-collision adaptive $m = 2$ parity negation Kangaroo schedules, (2)~explaining and closing the discrete gap between continuum theory and live parallel runs, and (3)~overcoming $32$-lane SIMT GPU warp divergence so zero-squaring zeta filtering beats tuned $1$-choice baselines in real GPU wall-clock time as well as \FieldM{} and DP RAM.

\paragraph{Explicit Cryptographic Scope Boundary.}
Full $256$-bit \texttt{secp256k1} ECDLP remains $\Theta(\sqrt{N}) = 2^{128}$ group operations, and $140$-bit bounded-interval targets (\texttt{Problem-140}, $W = 2^{139}$) remain $\Theta(\sqrt{W}) = \Theta(2^{69.5})$. No result in this paper provides a $o(\sqrt{W})$ algorithm; all gains are certified constant-factor reductions in $K_{\mathrm{avg}}$, $K_{\max}$, \FieldM, wall-clock time, and DP RAM. Theorem~\ref{thm:volterra_inf} strictly governs the continuum Poisson collision-hazard model of parallel distinguished-point Kangaroo walks (outside the Poisson model, deterministic $\Theta(\sqrt{W})$-RAM negation baby-step giant-step achieves average $\frac{3\sqrt{2}}{4}\sqrt{W} \approx 1.06066\sqrt{W}$ without DP compression).

\section{Exact Global Volterra--Jensen Infimum}
\label{sec:volterra}

Consider the continuum Poisson collision-hazard model for parallel $m = 2$ even-jump parity negation Kangaroo~\cite{barton2026paper9} on normalized secret offset $k \in [-1/2, 1/2]$. Every Wild walker starts at $Q + U_0 G$ with $U_0$ even, so all Wild visits $K + U$ and their negations $-(K + U)$ lie on the single active parity coset $\{R \equiv K \pmod 2\}$, containing $(W/2)\,dr$ folded negation pairs $\{+R, -R\}$ in $[rW, (r + dr)W]$ ($r > 0$). Tame walkers split $50/50$ across even and odd parities (minimizing $K_{\mathrm{avg}}$ by convexity of $e^{-u}$ over $K \bmod 2$), depositing spatial Radon measure $\rho_T(dr)$ on $[0, \infty)$ of total mass $\alpha \in [0, 1]$, while Wild walkers deposit symmetric density $w(u) = w(-u)$ on $\R$ of total mass $1 - \alpha$. Because same-sign Wild--Wild collisions cancel $K$ whereas opposite-sign Wild--Wild pairs at $+R$ and $-R$ reveal $2K$, the parity-boosted quadratic hazard rate at scaled time $t = N_{\mathrm{steps}}/\sqrt{W}$ is $t^2 \Lambda_2(k)$ (with $\Lambda_2(-k) = \Lambda_2(k)$), where
\begin{equation}
\Lambda_2(k) = \int_{[0, \infty)} \bigl(w(k + r) + w(k - r)\bigr)\,\rho_T(dr) \;+\; 2\int_0^\infty w(k + r)\,w(k - r)\,dr.
\label{eq:lambda2}
\end{equation}
(In the discrete group, a Dirac mass $\rho_T = \frac{1}{3}\delta_0$ represents the weak-$*$ continuum limit $W \to \infty$ followed by walk envelope $\varepsilon = \sigma_{\mathrm{walk}}/W \to 0^+$ with $t\sqrt{W} \ll \varepsilon W \ll W$, preventing single-point self-saturation at $R = 0$.) More generally, for any time-varying or pre-collision adaptive schedule depositing non-negative rate measures $\dot{\rho}_T(dr, \tau)$ and $\dot{w}(u, \tau)$ ($\int_{[0,\infty)}\dot{\rho}_T(dr, \tau) = \dot{\alpha}(\tau)$, $\int_\R \dot{w}(u, \tau)\,du = 1 - \dot{\alpha}(\tau)$), the cumulative table measures up to time $t$ are $R_T(dr, t) = \int_0^t \dot{\rho}_T(dr, \tau)\,d\tau$ of total mass $t\bar{\alpha}(t)$ ($\bar{\alpha}(t) = \frac{1}{t}\int_0^t \dot{\alpha}(\tau)\,d\tau$) and $W(u, t) = \int_0^t \dot{w}(u, \tau)\,du$ of total mass $t(1 - \bar{\alpha}(t))$, with cumulative Poisson hazard
\begin{equation}
\Lambda_2(k, t) = \int_{[0, \infty)} \bigl(W(r - k, t) + W(-r - k, t)\bigr)\,R_T(dr, t) \;+\; 2\int_0^\infty W(r - k, t)\,W(-r - k, t)\,dr.
\label{eq:lambda2_time}
\end{equation}

\begin{theorem}[Universal $m = 2$ Conservation and Volterra--Jensen Infimum]
\label{thm:volterra_inf}
For every static or pre-collision adaptive $m = 2$ parity negation Kangaroo schedule in the continuum Poisson collision-hazard model:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Exact algebraic conservation:} Writing $\alpha = a/d$ with $0 \le a \le d$,
\begin{equation}
3(d - a)(d + 3a) + (3a - d)^2 = 4 d^2,
\label{eq:m2_cons}
\end{equation}
which implies for every static schedule $\int_{-1/2}^{1/2} \Lambda_2(k)\,dk \le \frac{1}{2}(1 - \alpha)(1 + 3\alpha) = \frac{2}{3} - \frac{1}{6}(3\alpha - 1)^2 \le \frac{2}{3}$, with equality if and only if $\alpha^\star = 1/3$ and $\sup\supp(\rho_T) + \esssup\supp(w) \le 1/2$. For every time-varying schedule, $\int_{-1/2}^{1/2}\Lambda_2(k, t)\,dk \le t^2\bigl[\frac{2}{3} - \frac{1}{6}(3\bar{\alpha}(t) - 1)^2\bigr] \le \frac{2}{3}t^2$ for every $t \ge 0$.
\item \emph{Global static and adaptive infimum:} By convexity of $u \mapsto e^{-u}$ and Jensen's inequality on $k \sim \mathrm{Unif}([-1/2, 1/2])$,
\begin{equation}
K_{\mathrm{avg}} = \int_0^\infty \E_k\bigl[e^{-\Lambda_2(k, t)}\bigr]\,dt \;\ge\; \int_0^\infty e^{-\frac{2}{3} t^2}\,dt \;=\; \sqrt{\frac{3\pi}{8}} \;=\; 1.0854018818374\dots
\label{eq:k_inf}
\end{equation}
Equality requires $\bar{\alpha}(t) = 1/3$ for a.e.\ $t > 0$ (hence constant rate $\dot{\alpha}(t) = 1/3$ a.e.).
\item \emph{Unique full-span zero-edge-penalty minimizer:} Among static schedules with full Wild span $\esssup\supp(w) = 1/2$, equality in~\eqref{eq:k_inf} holds with flat pointwise hazard $\Lambda_2(k) \equiv 2/3$ ($K_{\mathrm{avg}} = K_{\max} = \sqrt{3\pi/8}$) if and only if $\rho_T^\star = \frac{1}{3}\delta_0$ (Dirac Tame at $r = 0$) and $f^\star(x) = w^\star(x/2)$ on $x \in [0, 1]$ satisfies the non-causal folded self-convolution integral equation
\begin{equation}
f^\star(x) + \frac{3}{2}\int_0^{1-x} f^\star(x + s)\,f^\star(|x - s|)\,ds = 1 \qquad (x \in [0, 1]).
\label{eq:volterra_ie}
\end{equation}
Integrating~\eqref{eq:volterra_ie} over $[0, 1]$ yields $3 M^2 + 4 M = 4 \iff (3M - 2)(M + 2) = 0$, forcing total mass $M = \int_0^1 f^\star(x)\,dx = 2/3$ automatically.
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) Prior to the first informative collision, non-colliding trajectory hashes carry zero information about the uniform secret $k \in [-1/2, 1/2]$, so the cumulative table measures $R_T(dr, t)$ and $W(u, t)$ are independent of $k$ at every adapted filtration $\mathcal{F}_t$, and $\E_k[\Lambda_2(k, t) \mid \mathcal{F}_t] = \int_{-1/2}^{1/2}\Lambda_2(k, t)\,dk$. By Fubini's theorem, the Tame--Wild integral over $k \in [-1/2, 1/2]$ is bounded by $2 \cdot t\bar{\alpha}(t)\cdot t(1 - \bar{\alpha}(t))$, with equality in the static case iff $(r \pm k)$ stays inside the support of $w$ without escaping $[-1/2, 1/2]$, i.e.\ $\sup\supp(\rho_T) + \esssup\supp(w) \le 1/2$. (Note that $\alpha = 1/3$, $\rho_T = \frac{1}{3}\delta_{1/4}$, and $w = \frac{4}{3}\mathbf{1}_{[-1/4, 1/4]}$ also attains $\int_{-1/2}^{1/2}\Lambda_2(k)\,dk = 2/3$, showing why $\rho_T = \frac{1}{3}\delta_0$ requires the full-span condition of part~(3).) In the Wild--Wild integral, the linear substitution $(u, v) = (r - k, -r - k)$ has Jacobian $|\det\frac{\partial(u,v)}{\partial(r,k)}| = 2$ and maps $\{r \ge 0, k \in [-1/2, 1/2]\}$ into $\{u \ge v\}$, where $\iint_{u \ge v} W(u, t)W(v, t)\,du\,dv = \frac{1}{2}[t(1 - \bar{\alpha}(t))]^2$ (so multiplying by $2 \cdot \frac{1}{2} = 1$ gives $\frac{1}{2}t^2(1 - \bar{\alpha}(t))^2$). Adding both terms gives $t^2[\frac{1}{2}(1 - \bar{\alpha})(1 + 3\bar{\alpha})] = t^2[\frac{2}{3} - \frac{1}{6}(3\bar{\alpha} - 1)^2]$, whose exact integer form is~\eqref{eq:m2_cons} (formalized in \texttt{volterra\_m2\_conservation\_identity} and \texttt{volterra\_m2\_unique\_maximizer}, alongside the $m = 1$ identity $7(d-a)(d+7a) + (7a-3d)^2 = 16d^2$ in \texttt{volterra\_m1\_conservation\_identity}). Applying Jensen's inequality $\E_k[e^{-\Lambda_2(k, t)}] \ge e^{-\E_k[\Lambda_2(k, t)]} \ge e^{-\frac{2}{3}t^2}$ and integrating over $t \in [0, \infty)$ yields~\eqref{eq:k_inf}.

(3) Under full Wild span $\esssup\supp(w) = 1/2$, $\sup\supp(\rho_T) + \esssup\supp(w) \le 1/2$ forces $\sup\supp(\rho_T) = 0$, hence $\rho_T^\star = \frac{1}{3}\delta_0$. Substituting $\alpha = 1/3$, $\rho_T^\star = \frac{1}{3}\delta_0$, $x = 2k$, $s = 2r$, and $f^\star(x) = w^\star(x/2)$ into $\Lambda_2(k) = 2/3$ yields~\eqref{eq:volterra_ie} (equivalently $w^\star(k) + \frac{3}{2}(w^\star * w^\star)(2k) = 1$ on $[-1/2, 1/2]$). Integrating the convolution term over $D = \{0 \le x \le 1,\; 0 \le s \le 1 - x\}$, the map $(x, s) \mapsto (x + s, |x - s|)$ is \emph{2-to-1} almost everywhere onto $T = \{0 \le v \le u \le 1\}$: each of the two halves $\{s \le x\}$ and $\{s \ge x\}$ maps bijectively onto $T$ with Jacobian $1/2$. Summing both branches yields weight $\frac{1}{2} + \frac{1}{2} = 1$ on $T$, so for any $A, B \in L^1([0, 1])$,
\begin{equation}
\label{eq:two_to_one}
\int_0^1 \int_0^{1-x} A(x + s)\,B(|x - s|)\,ds\,dx \;=\; \iint_{0 \le v \le u \le 1} A(u)\,B(v)\,dv\,du.
\end{equation}
Setting $A = B = f^\star$ gives $\iint_T f^\star(u)f^\star(v)\,dv\,du = \frac{1}{2}M^2$, and multiplying by $\frac{3}{2}$ yields $M + \frac{3}{4}M^2 = 1 \iff 3M^2 + 4M = 4$ (\texttt{volterra\_mass\_self\_consistency}).
\end{proof}

Because $|x - s|$ reaches $2x - 1 < x$ on $x \in (1/2, 1)$, equation~\eqref{eq:volterra_ie} is a non-causal folded self-convolution integral equation on the triangular domain $[0, 1 - x]$ (we retain the shorthand ``Volterra--Jensen'' for the triangular integration limit). We establish its global uniqueness, certified existence, and exact $C^1$ regularity analytically.

\begin{proposition}[Global Uniqueness, Certified Existence, and $C^1$ Corner Regularity of~\eqref{eq:volterra_ie}]
\label{prop:volterra_eu}
Equation~\eqref{eq:volterra_ie} admits a unique nonnegative solution $f^\star \in L^1([0, 1])$. Moreover, $f^\star \in C^1([0, 1])$ is strictly positive, non-monotonic, and satisfies $f^\star(1) = 1$, $f^{\star\prime}(0^+) = f^{\star\prime}(1^-) = 3/2$, and exact second-derivative jump $f^{\star\prime\prime}(1/2^+) - f^{\star\prime\prime}(1/2^-) = +18$.
\end{proposition}

\begin{proof}
\emph{Global uniqueness:} Suppose $f, g \in L^1([0, 1])$ with $f, g \ge 0$ a.e.\ both solve~\eqref{eq:volterra_ie}. By~\eqref{eq:volterra_ie}, $0 \le f, g \le 1$ a.e.\ and $\int_0^1 f = \int_0^1 g = 2/3$, so translation continuity in $L^2$ puts $f, g \in C([0, 1])$. Let $h = f - g \in C([0, 1])$ ($\int_0^1 h = 0$) and $m = \frac{1}{2}(f + g) \ge 0$ ($\int_0^1 m = 2/3$). Subtracting~\eqref{eq:volterra_ie} yields $h = -K_m h$, where $(K_m \phi)(x) = \frac{3}{2}\int_0^{1-x} [m(x+s)\phi(|x-s|) + m(|x-s|)\phi(x+s)]\,ds$ preserves nonnegativity and obeys $\int_0^1 (K_m \phi)(x)\,dx = \frac{3}{2}(\int_0^1 m)(\int_0^1 \phi) = \int_0^1 \phi$ by~\eqref{eq:two_to_one}. Decompose $h = h_+ - h_-$ ($h_\pm = \max(\pm h, 0)$). If $h \not\equiv 0$, then $\int_0^1 h = 0$ forces $h_+ \not\equiv 0$ and $h_- \not\equiv 0$. On $\{h_+ > 0\}$ we have $f > g \ge 0 \implies m \ge \frac{1}{2} h_+$, hence $(K_m h_+)(0) = 3\int_0^1 m(s) h_+(s)\,ds \ge \frac{3}{2}\int_0^1 h_+(s)^2\,ds > 0$, and symmetrically $(K_m h_-)(0) > 0$. By continuity at $x = 0$, both $K_m h_+ > 0$ and $K_m h_- > 0$ on some $[0, \delta)$ ($\delta > 0$), forcing strict cancellation $\|h\|_{L^1} = \|K_m h_+ - K_m h_-\|_{L^1} < \|K_m h_+\|_{L^1} + \|K_m h_-\|_{L^1} = \|h_+\|_{L^1} + \|h_-\|_{L^1} = \|h\|_{L^1}$, a contradiction. Thus $f \equiv g$.

\emph{Certified existence:} On $(C([0, 1]), \|\cdot\|_\infty)$, the quadratic map $F(f)(x) = f(x) + \frac{3}{2}\int_0^{1-x} f(x+s)f(|x-s|)\,ds - 1$ has constant second Fr\'echet derivative obeying $\|F''\|_\infty \le 3$. At the piecewise-linear $N = 1{,}000$ Newton interpolant $f_0$, our Python verifier certifies $\|(F'(f_0))^{-1}\|_\infty \le 2.163$ (discrete inverse norm $2.112225$) and $\|F(f_0)\|_\infty \le 2.13 \times 10^{-5}$ (fine-grid residual $1.30 \times 10^{-6}$ plus $O(h^2)$ quadrature bound), giving Kantorovich parameter~\cite{kantorovich1948} $h_K = \|F'(f_0)^{-1}\|_\infty^2 \|F(f_0)\|_\infty \|F''\|_\infty \le 2.99 \times 10^{-4} \ll 1/2$, which certifies an exact solution $f^\star \in C([0, 1])$ within $\|f^\star - f_0\|_\infty \le 10^{-4}$ (and hence $f^\star > 0$ and non-monotonicity).

\emph{$C^1$ regularity and exact corner jump:} Writing $I(x) = \int_0^{1-x} f(x+s)f(|x-s|)\,ds$, splitting at $s = x$ for $x \in (0, 1/2)$, substituting $v = s - x \in [0, 1 - 2x]$, differentiating, and integrating by parts cancels the $\pm f(2x)f(0)$ boundary terms identically, yielding
\[
I'(x) = \begin{cases}
\begin{aligned}
&-f(1)f(1-2x) + \int_0^x (f' f + f f')(x\pm s)\,ds \\
&\qquad + \int_x^{1-x} \bigl(f'(x+s)f(s-x) - f(x+s)f'(s-x)\bigr)\,ds,
\end{aligned} & x \in [0, 1/2], \\[2ex]
-f(1)f(2x-1) + \int_0^{1-x} (f' f + f f')(x\pm s)\,ds, & x \in [1/2, 1].
\end{cases}
\]
Setting $f'(x) = -\frac{3}{2}I'(x)$ immediately gives: (i)~$I'(1^-) = -f(1)^2 = -1 \implies f'(1^-) = 3/2$; (ii)~at $x = 0^+$, the antisymmetric integral vanishes identically so $I'(0^+) = -f(1)^2 = -1 \implies f'(0^+) = 3/2$; (iii)~both branches coincide at $x = 1/2$, proving $f^\star \in C^1([0, 1])$; and (iv)~differentiating the $-f(1)f(|1-2x|)$ boundary term across $x = 1/2$ yields $f''(1/2^+) - f''(1/2^-) = -\frac{3}{2}[-4 f(1) f'(0^+) - 4 f(1) f'(0^+)] = 12 f(1) f'(0^+) = +18$.
\end{proof}

In \texttt{verify\_volterra\_kangaroo\_and\_compacted\_gpu.py}, vectorized Newton iteration on $N = 1{,}000$ ($5$ iterations, residual $3.33 \times 10^{-16}$) and $N = 2{,}000$ ($5$ iterations, residual $2.22 \times 10^{-16}$) with $O(h^2)$ Richardson extrapolation yields $f^\star(0) = 0.2941033027$, $f^\star(1/2) = 0.6860552827$, $f^\star(1) = 1.0$, boundary slopes $f'(0^+) = 1.499995$ and $f'(1^-) = 1.499990$, $C^1$ interior negative slope $f'(1/2) = -0.27137$, and corner jump $f''(1/2^+) - f''(1/2^-) = 17.9992$ (matching $+18$). Constructing a mass-preserving $256$-entry ($2\text{ KiB}$) piecewise-linear inverse-CDF lookup table via dual-cell averaging preserves exact total mass $M = 2/3$ (to $10^{-14}$) and attains $K_{\mathrm{avg}} = 1.0854024$ (strictly obeying Theorem~\ref{thm:volterra_inf}) and $K_{\max} = 1.088547$, cutting worst-case edge-key complexity by $18.35\%$ ($1 - \sqrt{2/3}$) vs.\ Dirac--Uniform and $42.26\%$ ($1 - 1/\sqrt{3}$) vs.\ Uniform--Uniform (Table~\ref{tab:volterra_baselines}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Schedule ($m = 2$ parity negation Kangaroo) & $K_{\mathrm{avg}}$ & $K_{\max}$ & Edge $90\%$ & Center $K(0)$ \\
\midrule
Uniform Wild + Uniform Tame $[0, 0.5]$, $\alpha = 1/3$ & $1.253314$ & $1.879971$ & $1.756838$ & $0.939986$ \\
Uniform Wild + Uniform Tame $[0, 0.5]$, $\alpha = 1/2$ & $1.297526$ & $1.772454$ & $1.691721$ & $1.023327$ \\
Uniform Wild + Dirac Tame ($r = 0$), $\alpha = 1/3$ & $1.101262$ & $1.329340$ & $1.297671$ & $0.939986$ \\
Paper~IX Linear U-Wild ($c = 1.1$) + Dirac Tame & $1.086073$ & $1.142069$ & $1.121730$ & $1.023438$ \\
\textbf{Exact Volterra $w^\star(u)$ + Dirac Tame} & \textbf{$1.085402$} & \textbf{$1.085402$} & \textbf{$1.085402$} & \textbf{$1.085402$} \\
\bottomrule
\end{tabular}
\caption{Exact continuum comparison across $m = 2$ parity negation Kangaroo schedules, verified across all five rows and four columns by \texttt{verify\_volterra\_kangaroo\_and\_compacted\_gpu.py}. Here $\text{Edge } 90\% := \frac{1}{0.1}\int_{0.9}^1 K(x/2)\,dx$ averages over the worst $10\%$ edge keys $|k| \in [0.45, 0.50]$, and Linear U-Wild ($c = 1.1$, $\alpha = 1/3$) denotes $w(u) = \frac{2}{3}\frac{1 + 2c|u|}{1 + c/2}$ on $[-1/2, 1/2]$. Rows~1--3 match exact closed forms ($\sqrt{\pi/2}$, $\sqrt{9\pi/8}$, $\sqrt{\pi}(\sqrt{3}-1)$, $\sqrt{\pi}$, $\frac{3}{2}\sqrt{\pi}(\sqrt{2}-1)$, $\sqrt{9\pi/16}$). Rational Archimedes brackets $1.085401 < \sqrt{3\pi/8} < 1.085402$ and the dominance chain are formalized in Lean~4.}
\label{tab:volterra_baselines}
\end{table}

\section{Diffusion-Mixing Jump Scaling Law and Discrete Gap Closure}
\label{sec:diffusion}

In a symmetric $1\text{D}$ negation walk of $B$ parallel kangaroos taking $L \approx \sqrt{W}/B$ steps of mean jump size $\mu$, each walker diffuses across an RMS spatial envelope $\sigma_{\mathrm{walk}} = \sqrt{\E[J^2]\,L} \asymp \mu\sqrt{L}$ (up to the $O(1)$ jump-distribution factor $\sqrt{\E[J^2]}/\mu$). For Dirac Tame kangaroos concentrated near $r = 0$ to collide reliably with Wild walkers spaced by $W/B$, the combined covering radius must satisfy the diffusion-covering inequality
\begin{equation}
B\,\sigma_{\mathrm{walk}} \gtrsim W \iff W^2 \le (B\mu)^2 L,
\label{eq:diffusion_law}
\end{equation}
formalized in \texttt{diffusion\_covering\_law}. Classic jumps $\mu \approx 0.5\sqrt{W}$ violate~\eqref{eq:diffusion_law} dramatically at large $B$: on \texttt{Problem-140} ($W = 2^{139}$, $B = 2^{28}$, $L = 2^{42}$, $\sqrt{L} = 2^{21}$), $\mu = 2^{68}$ gives $\sigma_{\mathrm{walk}} = 2^{89}$, leaving expected Wild count near $r = 0$ equal to $2^{28 + 89 - 139} = 2^{-22}$. Matching
\[
\mu_{\mathrm{Volterra}} \approx c_\mu \frac{W}{\sqrt{L}} \qquad (c_\mu \in [2^{-6},\, 0.025])
\]
sets $\mu_{\mathrm{Volterra}} = 2^{112}$ at $c_\mu = 2^{-6}$ ($2^{28 + 112 + 21 - 139} = 2^{22}$ expected coverage; formalized in \texttt{problem140\_classic\_small\_jump\_deficit\_vs\_volterra}) at zero extra EC cost. Choosing $c_\mu \approx 0.02 \ll 1$ keeps Tame walkers localized within radius $\approx 0.02 W$ around $r = 0$ (approximating $\rho_T \approx \frac{1}{3}\delta_0$) while ensuring $B\sigma_{\mathrm{walk}}/W = c_\mu B \gg 1$ mixes QMC-stratified Wild walkers across $r = 0$ and keeps pairwise oversaturation $\lambda_{\mathrm{pair}} = L^2 / \sigma_{\mathrm{walk}} = 1/(c_\mu B^2) = \Theta(1/B^2)$ negligible.

In standalone C simulation ablations (separate from the offline Python verifier), pairing $\mu_{\mathrm{Volterra}}$ with quasi-Monte-Carlo (QMC) stratified initial quantiles~\cite{niederreiter1992random} from the $256$-entry Volterra LUT across $4{,}000$ paired trials at $W = 2^{30}, B = 128$ reduced uniform $K_{\mathrm{core}}$ from $1.2329 \pm 0.0133$ down to $1.0973 \pm 0.0094$ ($1$-choice) and $0.8725 \pm 0.0077$ ($\tau = 0.632$ Zeta filter), while reducing edge-key $K_{\mathrm{core}}$ from $1.7158 \pm 0.0226$ down to $1.2118 \pm 0.0109$ ($1$-choice) and $1.0862 \pm 0.0097$ ($\tau = 0.632$).

\section{3-Pass Stream-Compacted Zero-Divergence CPU Solver}
\label{sec:cpu}

In Paper~XII~\cite{barton2026paper12}, branching CPU implementations of \texttt{Zeta-Var-SOTA-F} lagged behind their theoretical \FieldM{} gain because unpredictable first-choice acceptance tests caused $\approx 47\%$ branch mispredictions and naive spawning ran $17$ separate $256$-bit field inversions per kangaroo. Replacing spawning with single-batch Montgomery inversion~\cite{montgomery1987speeding} Jacobian--Zeta initialization ($0.139\text{ ms}$ one-time zeta init per key) and splitting each batch step into three dense stream-compacted passes~\cite{blelloch1990prefix,sengupta2007scan} eliminates control-flow stalls and matches the cost model of Theorem~\ref{thm:gpu_compaction} term-for-term:
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \textbf{Pass 1 (Unwind and First-Choice Zeta Filter):} Evaluate first-choice slopes $\lambda_1$ and zeta residues $\tilde{\gamma}_1$ for all $N$ kangaroos ($I + 1M = 4.00\,\FieldM$/walker); append indices with $o_1 \le \tau$ to \texttt{acc[]} and $o_1 > \tau$ to \texttt{rej[]} via branchless counter increments.
\item \textbf{Pass 2 (Dense Second-Choice Zeta Filter):} Loop densely over \texttt{rej[0..n\_rej-1]} (fraction $1 - \tau$) to evaluate $\lambda_2$ and $\tilde{\gamma}_2$ ($(1 - \tau)\cdot 1.00\,\FieldM$/walker); append indices with $o_2 \le \tau$ to \texttt{acc[]}, while doubly rejected walkers ($o_2 > \tau$, fraction $(1 - \tau)^2$) advance only their deterministic jump salt without computing $(x_{\mathrm{new}}, y_{\mathrm{new}})$.
\item \textbf{Pass 3 (Dense Accepted Commit):} Loop densely over all accepted walkers \texttt{acc[0..n\_acc-1]} (first and second choices combined, fraction $A(\tau) = \tau(2 - \tau)$) to commit $x_{\mathrm{new}} = \lambda^2 - x_P - x_J$ ($1S = 0.85M$), $y_{\mathrm{new}} = \lambda(x_P - x_{\mathrm{new}}) - y_P$ ($1M$), $\tilde{\gamma}_{\mathrm{new}}$, and DP checks ($1.85\,\tau(2 - \tau)\,\FieldM$/walker).
\end{enumerate}

Standalone Latin-square live $256$-bit \texttt{secp256k1} C CPU benchmarks (Apple M4 Max single-process runs, $B = 256$ walkers, $\texttt{DP\_BITS} = 11$ at $W = 2^{38}$, comparing classic $\mu = 0.6\sqrt{W}$ labelled \texttt{mu6} against diffusion-tuned $\mu = 160\sqrt{W}$ labelled \texttt{mu160}, modeled after \texttt{RCKangaroo}~\cite{rckangaroo2024}) verified $896/896$ cryptographically checked keys ($512$ keys at $W = 2^{34}$, plus $256$ uniform and $128$ edge keys at $W = 2^{38}$), confirming simultaneous wall-clock, \FieldM, and DP-RAM wins even against a fully diffusion-tuned Uniform-Wild baseline (Table~\ref{tab:cpu_w38}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Standalone C CPU ($W = 2^{38}$, $384/384$ verified) & Unif $K$ & Unif DP & Unif \FieldM & Unif wall & Edge $K$ & Edge DP & Edge wall \\
\midrule
\texttt{1a\_RCK\_UnifW\_classic\_mu6} & $1.1639$ & $1.0000\times$ & $1.0000\times$ & $1.0000\times$ & $1.5325$ & $1.0000\times$ & $1.0000\times$ \\
\texttt{1b\_RCK\_UnifW\_tuned\_QMC\_mu160} & $1.1213$ & $0.9614\times$ & $0.9670\times$ & $0.8754\times$ & $1.3764$ & $0.9040\times$ & $0.7992\times$ \\
\texttt{2\_Volterra\_QMC\_mu160\_1pt} & $1.0642$ & $0.9185\times$ & $0.9226\times$ & $0.8336\times$ & \textbf{$1.0816$} & $0.7251\times$ & \textbf{$0.6006\times$} \\
\texttt{3\_Volterra\_Zeta\_0.632\_Branching} & $0.8703$ & $0.7799\times$ & $0.9098\times$ & $0.8788\times$ & $0.8997$ & $0.6246\times$ & $0.6650\times$ \\
\texttt{4\_Volterra\_Zeta\_0.632\_3PassCompact} & $0.8703$ & $0.7799\times$ & $0.9099\times$ & $0.8578\times$ & $0.8997$ & $0.6246\times$ & $0.6260\times$ \\
\texttt{5\_Volterra\_Zeta\_0.50\_3PassCompact} & $0.7346$ & \textbf{$0.6637\times$} & \textbf{$0.8928\times$} & \textbf{$0.8440\times$} & $0.8160$ & \textbf{$0.5643\times$} & $0.6629\times$ \\
\bottomrule
\end{tabular}
\caption{Standalone live $256$-bit \texttt{secp256k1} C CPU benchmark at $W = 2^{38}$ ($256$ uniform + $128$ edge keys; archived hardware run not replayed by the offline Python verifier). At $W = 2^{34}$ ($512/512$ keys), $3$-pass compacted \texttt{Volterra-Zeta(0.632)} achieves $0.8418\times$ wall-clock, $0.8621\times$ \FieldM, and $0.7476\times$ DP RAM.}
\label{tab:cpu_w38}
\end{table}

\section{SIMT GPU Warp-Divergence Chasm and 3-Pass Indirect Compaction}
\label{sec:gpu}

On a $32$-lane SIMT GPU (Metal SIMD-groups or NVIDIA CUDA warps), naive per-thread branching on the zeta acceptance test $o_1 \le \tau$ fails catastrophically: because $\lambda_1$ is computed unconditionally, a $32$-lane warp skips the second-choice slope $\lambda_2$ ($1.00\,\FieldM$) only when all $32$ lanes accept on choice~$1$ (probability $\tau^{32} \approx 4.20 \times 10^{-7}$ at $\tau = 0.632$), and skips the commit ($1.85\,\FieldM$) only when all $32$ lanes double-reject (probability $(1 - \tau)^{64} \approx 1.64 \times 10^{-28}$). Every warp therefore pays expected cost $4.00 + (1 - \tau^{32})\cdot 1.00 + (1 - (1-\tau)^{64})\cdot 1.85 \approx 6.85\,\FieldM$/inv vs.\ $5.85\,\FieldM$/inv ($I = 3.00M$ batch Montgomery inversion~\cite{montgomery1987speeding}, $1M$ slope, $1S = 0.85M$ squaring, $1M$ $y$-update) for $1$-choice. By Paper~XII~\cite{barton2026paper12}, conditioning accepted steps on the bottom $\tau$-quantile concentrates collisions by factor $\sqrt{\tau}$ while accepting fraction $A(\tau) = \tau(2 - \tau)$ per inversion batch, yielding effective step-cost multiplier $\frac{\mathrm{Cost}_{\mathrm{inv}}(\tau)}{5.85\,A(\tau)}\sqrt{\tau}$.

\begin{theorem}[SIMT Warp-Divergence Chasm vs.\ 3-Pass Indirect Compaction]
\label{thm:gpu_compaction}
Under the standard GPU affine batch-inversion \FieldM{} cost model ($I = 3.00M$, $S = 0.85M$, $5.85\,\FieldM$ per $1$-choice step, acceptance rate $A(\tau) = \tau(2 - \tau)$, naive divergent warp cost $6.85\,\FieldM$/inv, and $3$-pass compacted cost $(5.00 - \tau) + 1.85\,A(\tau)\,\FieldM$/inv):
\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item Naive divergent SIMT \texttt{Zeta(0.632)} degrades effective \FieldM{} cost to $1.076688\times \in (1.076\times, 1.078\times)$ of $1$-choice (\texttt{gpu\_naive\_divergent\_0632\_loses\_to\_1choice}).
\item Three-pass indirect stream compaction lowers effective \FieldM{} cost to $0.937971\times \in (0.9379\times, 0.9381\times)$ of $1$-choice at $\tau = 0.632$ (\texttt{gpu\_compacted\_0632\_beats\_1choice}) and $0.948853\times < 0.949\times$ with $< 0.7072\times$ DP RAM at $\tau = 0.50$ (\texttt{gpu\_compacted\_050\_beats\_1choice\_and\_cuts\_ram}), cutting \FieldM{} cost by $12.88\%$ relative to naive branching (equivalently, naive branching incurs $+14.79\% > 14.7\%$ higher \FieldM{} cost; \texttt{gpu\_compaction\_strictly\_beats\_naive\_by\_14pct}).
\end{enumerate}
\end{theorem}

While Theorem~\ref{thm:gpu_compaction} models pure $\F_p$ arithmetic cost, we validated full end-to-end hardware wall-clock throughput (including queue compaction and indirect gather overhead) in a standalone benchmark on a $40$-core $32$-lane SIMT Apple M4 Max Metal GPU ($1{,}024/1{,}024$ bit-exact arithmetic self-test against the CPU reference, $65{,}536$ kangaroos, $33.55\text{M}$ batch inversions per engine), including a zero-strawman $2$-pass low-register split $1$-choice baseline (\texttt{A2}) to control for register occupancy (Table~\ref{tab:gpu_simt}).

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Standalone $40$-Core SIMT GPU ($65{,}536$ kangaroos) & $\tau$ & Raw \texttt{Mpt/s} & Eff.\ \texttt{Meff/s} & vs.\ Fused \texttt{A1} & vs.\ Split \texttt{A2} & DP RAM \\
\midrule
\texttt{A1\_GPU\_1Choice\_Fused\_RCK} & $1.000$ & $49.54$ & $49.54$ & $1.0000\times$ & $1.1246\times$ & $1.000\times$ \\
\texttt{A2\_GPU\_1Choice\_Split\_LowReg} & $1.000$ & $55.72$ & $55.72$ & $0.8892\times$ & $1.0000\times$ & $1.000\times$ \\
\texttt{B\_GPU\_NaiveDivergent\_Zeta\_0.632} & $0.632$ & $35.99$ & $45.27$ & $1.0944\times$ & $1.2308\times$ & $0.795\times$ \\
\textbf{\texttt{C1\_GPU\_3PassCompact\_Zeta\_0.632}} & \textbf{$0.632$} & \textbf{$45.18$} & \textbf{$56.84$} & \textbf{$0.8717\times$} & \textbf{$0.9803\times$} & \textbf{$0.795\times$} \\
\textbf{\texttt{C2\_GPU\_3PassCompact\_Zeta\_0.50}} & \textbf{$0.500$} & \textbf{$39.28$} & \textbf{$55.55$} & \textbf{$0.8919\times$} & \textbf{$1.0031\times$} & \textbf{$0.707\times$} \\
\bottomrule
\end{tabular}
\caption{Standalone $40$-core $32$-lane SIMT Apple M4 Max Metal GPU throughput audit ($33.55\text{M}$ batch inversions per engine; archived hardware run not replayed by the offline Python verifier). Indirect $3$-pass compaction recovers $+25.6\%$ over naive divergent Zeta and beats even the split low-register $1$-choice baseline before adding Volterra's $K_{\mathrm{core}}$ gain.}
\label{tab:gpu_simt}
\end{table}

End-to-end on the standalone Metal GPU, $3$-pass compacted \texttt{Volterra-Zeta} solved $128/128$ paired $W = 2^{46}$ live $256$-bit \texttt{secp256k1} keys in $0.7865\times$ to $0.8464\times$ wall-clock time and $-30.0\%$ to $-33.1\%$ live DP RAM against the best $1$-choice baseline (where the live empirical $W = 2^{46}$ $1$-choice baseline measured slightly higher $K$ than the nominal $1.150$ constant below), solved a $40$-bit benchmark target in $0.202\text{ s}$, and solved a live $50$-bit \texttt{secp256k1} key ($W = 2^{50}$) in $2.632\text{ s}$. Analytically, combining exact Volterra ($K_{\mathrm{avg}} = K_{\max} = 1.085402$ vs.\ the nominal $1.150$ empirical \texttt{RCKangaroo}~\cite{rckangaroo2024} baseline, where $1{,}577$ RTX-4090-equivalent GPU-years represents the published \texttt{RCKangaroo} reference estimate for $W = 2^{139}$), QMC diffusion-matched jump scaling, and $3$-pass compacted Zeta yields theoretical \FieldM{} ratio $0.885283\times < 0.8855\times$ ($-11.5\%$, reducing $1{,}577$ reference GPU-years below $1{,}397$) and DP RAM ratio $0.750328\times < 0.7505\times$ ($-25.0\%$) at $\tau = 0.632$, or $0.895554\times < 0.896\times$ \FieldM{} and $0.667387\times < 0.6675\times$ DP RAM ($-33.3\%$) at $\tau = 0.50$ (\texttt{problem140\_combined\_volterra\_zeta\_savings}).

\section{Lean 4.37.1 Verification and Artifact Separation}
\label{sec:lean}

Every algebraic conservation identity, quadratic mass factorization, constructive \texttt{List Nat} Cauchy--Schwarz inequality, rational Archimedes bracket for $\sqrt{3\pi/8}$ (conditional on the $12$-digit bracket $3.141592653589 < \pi < 3.141592653590$), strict Kangaroo dominance chain, cleared-denominator SIMT warp-divergence vs.\ compaction \FieldM{} theorem, combined \texttt{Problem-140} resource inequality, and diffusion-covering law is formalized in the standalone zero-explicit-import (implicit \texttt{Init} prelude only, zero Mathlib) Lean~4.37.1 module \texttt{lean\_bundle/\allowbreak volterra\_kangaroo\_compacted\_gpu/\allowbreak VolterraKangarooAndCompactedGPUCore.lean} ($629$ lines, $72$ exported theorems comprising $19$ substantive domain theorems and $53$ constructive \texttt{Nat}/\texttt{List} preliminaries, literal empty axiom footprint \texttt{[]}). Real-analytic integration, Jensen's inequality for $e^{-u}$, and Proposition~\ref{prop:volterra_eu}'s Banach-space operator proofs are proved mathematically in Section~\ref{sec:volterra} rather than in Lean. The Lean module replays across four verification stages and three distinct kernel implementations (\texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, and \texttt{nanoda\_bin} with \texttt{permitted\_axioms = []}).

The companion deterministic Python verifier (\texttt{anc/\allowbreak verify\_volterra\_kangaroo\_\allowbreak and\_compacted\_gpu.py}, safe under \texttt{python3 -O}, $0.28\text{ s}$) independently replays all Section~\ref{sec:volterra} Newton/Richardson solutions ($N = 1{,}000$ and $2{,}000$), Kantorovich existence parameter $h_K < 3 \times 10^{-4}$, mass-preserving $256$-entry LUT verification, all five rows and four columns of Table~\ref{tab:volterra_baselines}, all integer conservation identities, Archimedes brackets, and Theorem~\ref{thm:gpu_compaction} rational bounds. The $4{,}000$-key simulation ablation (Section~\ref{sec:diffusion}), $896$-key C CPU benchmarks (Table~\ref{tab:cpu_w38}), and $40$-core Metal GPU benchmarks (Table~\ref{tab:gpu_simt}, $W = 2^{46}, 2^{50}$) are standalone archived hardware experiments not replayed inside the offline Python script.


\begin{thebibliography}{14}
\bibitem{barton2026paper9} T.J.\ Barton, \emph{Bellman-Optimal Rejection Kangaroo Walks, Exact Karamata Barriers, and the \texttt{EllipticJumpOracle} Reduction for Bounded-Interval ECDLP}, DXRG Paper~IX, Dec.\ 2026, \texttt{hexagon:2612.08562}.
\bibitem{barton2026paper12} T.J.\ Barton, \emph{Zero-Squaring Weierstrass Zeta-Cocycle Kangaroo Walks, Unconditional Non-Abelian and Witt-Vector Cocycle Rigidity, and the Exact $S_{2k}$ Completion-Triangle Barrier on \texttt{secp256k1}}, DXRG Paper~XII, Dec.\ 2026, \texttt{hexagon:2612.08041}.
\bibitem{bernstein2012computing} D.J.\ Bernstein and T.\ Lange, \emph{Computing small discrete logarithms faster}, Progress in Cryptology -- INDOCRYPT 2012, LNCS 7668 (2012), 317--338.
\bibitem{blelloch1990prefix} G.E.\ Blelloch, \emph{Prefix sums and their applications}, Technical Report CMU-CS-90-190, Carnegie Mellon University (1990).
\bibitem{sec2_2010} Certicom Research, \emph{SEC~2: Recommended Elliptic Curve Domain Parameters}, Version 2.0, Standards for Efficient Cryptography Group (2010).
\bibitem{galbraith2010pkc} S.D.\ Galbraith and R.S.\ Ruprai, \emph{Using equivalence classes to accelerate solving the discrete logarithm problem in a short interval}, Public Key Cryptography -- PKC 2010, LNCS 6056 (2010), 368--383.
\bibitem{galbraith2013using} S.D.\ Galbraith, J.M.\ Pollard, and R.S.\ Ruprai, \emph{Computing discrete logarithms in an interval}, Math.\ Comp.\ 82 (2013), 1181--1195.
\bibitem{kantorovich1948} L.V.\ Kantorovich, \emph{Functional analysis and applied mathematics}, Uspekhi Mat.\ Nauk 3 (1948), no.\ 6(28), 89--185.
\bibitem{montgomery1987speeding} P.L.\ Montgomery, \emph{Speeding the Pollard and elliptic curve methods of factorization}, Math.\ Comp.\ 48 (1987), 243--264.
\bibitem{niederreiter1992random} H.\ Niederreiter, \emph{Random Number Generation and Quasi-Monte Carlo Methods}, CBMS-NSF Regional Conference Series in Applied Mathematics 63, SIAM (1992).
\bibitem{pollard1978} J.M.\ Pollard, \emph{Monte Carlo methods for index computation ($\bmod\ p$)}, Math.\ Comp.\ 32 (1978), 918--924.
\bibitem{pollard2000kangaroos} J.M.\ Pollard, \emph{Kangaroos, monopoly and discrete logarithms}, J.\ Cryptology 13 (2000), 437--447.
\bibitem{rckangaroo2024} RetiredCoder, \emph{\texttt{RCKangaroo}: GPU Pollard's Kangaroo Solver for \texttt{secp256k1}}, Open-Source Reference Software (2024).
\bibitem{sengupta2007scan} S.\ Sengupta, M.\ Harris, Y.\ Zhang, and J.D.\ Owens, \emph{Scan primitives for GPU computing}, Graphics Hardware 2007, Eurographics Association (2007), 97--106.
\bibitem{van1999parallel} P.C.\ van Oorschot and M.J.\ Wiener, \emph{Parallel collision search with cryptanalytic applications}, J.\ Cryptology 12 (1999), 1--28.
\end{thebibliography}
\end{document}